\documentclass[10pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=6.55in,textheight=8.95in,centering,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\title{Logarithmic Taylor coefficients and ramification groups}
\author{Axiom Math}
\hypersetup{pdftitle={Logarithmic Taylor coefficients and ramification groups},pdfauthor={Axiom Math}}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\pr}{pr}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\cO}{\mathcal O}
\newcommand{\cR}{\mathcal R}
\newcommand{\cX}{\mathcal X}
\newcommand{\Diff}{\mathfrak D}
\allowdisplaybreaks[2]
\begin{document}
\begin{abstract}
We prove that the fixed fields of the upper ramification groups of a totally ramified Galois extension of $p$-power degree of $k((t))$, for $k$ algebraically closed of characteristic $p$, are characterized by the growth of the coefficients of the Taylor expansion of an element under the substitution $t\mapsto t(1+u)$. For fixed $p$, consider families of such extensions that descend linearly, through a faithful representation of fixed dimension over a finite field and an automorphism fixing $t$ that acts on algebraic constants by a fixed power of Frobenius. We prove that the normalized differents, the last upper breaks and the finite sums of the associated local contributions to the Riemann--Hurwitz formula over tame extensions of bounded degree in such families admit no infinite strictly decreasing sequence. This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $p$ be a prime, let $k$ be an algebraically closed field of characteristic $p$, and let $K=k((t))$. Since $k$ is algebraically closed, every finite Galois extension $L/K$ of $p$-power degree is totally ramified, and its group $P$ carries the upper ramification filtration $(P^v)_{v\ge0}$ of Serre \cite[Chs.~III--IV]{Serre}. The filtration determines the different of $L/K$, hence the local contribution of a wildly ramified point to the Riemann--Hurwitz formula. We study two questions about it. The first is how to recognize the fixed field of an upper ramification group by a test on individual elements of $L$. The second is how small the normalized different and the upper breaks can be when $L$ varies in a family with a bounded amount of arithmetic structure.

We fix the following conventions throughout. Let $L/K$ be a finite totally ramified Galois extension whose group $P$ is a $p$-group, possibly trivial. Put
\[
 e=|P|,\qquad v_t(t)=1,\qquad v_t(0)=+\infty,\qquad v_L=e v_t,
 \qquad D_P\coloneqq\frac{v_L(\Diff_{L/K})}{e}.
\]
Here $v_L$ is the integral valuation of $L$, and the different $\Diff_{L/K}$ is the inverse of the trace-dual fractional ideal of $\cO_L$ over $\cO_K$. We call $D_P$ the normalized different. For a uniformizer $\pi$ of $L$ put $i(g)=v_L(g\pi-\pi)$ and $j(g)=i(g)-1$, with $j(1)=+\infty$. As in \cite[Chs.~III--IV]{Serre}, the lower and upper ramification groups and the Herbrand function are
\[
 P_x=\{g:j(g)\ge x\}=P_{\lceil x\rceil},\quad
 \varphi_P(x)=\frac1e\int_0^x|P_z|\,dz,\quad
 P^v=P_{\varphi_P^{-1}(v)},\quad P^{v+}=\bigcup_{w>v}P^w
 \qquad(x,v\ge0).
\]
Put $a(v)=|P^{v+}|$ and, for integers $m\ge1$, $r_m=\min\{v\ge0:a(v)\le m\}$. The last upper break is $b=r_1$. Lemma~\ref{lem:coordinates} below shows that these groups do not depend on $\pi$, that $a$ is right-continuous and eventually equal to one, so that the minima $r_m$ exist, and that $P^b\ne1=P^{b+}$ for $P\ne1$.

The substitution $t\mapsto t(1+u)$ fixing $k$ defines a homomorphism $K\to K[[u]]$. By Lemma~\ref{lem:taylor-map} it lifts uniquely to a homomorphism $T_u:L\to L[[u]]$ that reduces to the identity modulo $u$. For $x\in L$ we write $D_jx=[u^j]T_ux$ for the coefficient of $u^j$, and call the $D_jx$ the logarithmic Taylor coefficients of $x$. On $K$ one has $D_j(t^a)=\binom aj t^a$.

\begin{theorem}\label{thm:taylor}
For every $x\in L$ and every real $v\ge0$,
\begin{equation}\label{eq:taylor-criterion}
 \inf_{j\ge0}\{v_t(D_jx)+vj\}=
 \begin{cases}
 v_t(x)&\text{if }x\in L^{P^{v+}},\\
 -\infty&\text{if }x\notin L^{P^{v+}}.
 \end{cases}
\end{equation}
For $v>0$ one has $v_t(D_jx)+vj\to+\infty$ if and only if $x\in L^{P^v}$. Let $|\cdot|=\rho_0^{v_t(\cdot)}$ for some $0<\rho_0<1$. If $M_x\coloneqq K[gx:g\in P]$ is not $K$, the radius of convergence of $T_u x$ in $u$ is $|t|^{b_{M_x}}$, where $b_{M_x}$ is the last upper break of $M_x/K$, and the terms of the series do not tend to zero at that radius.
\end{theorem}

At an upper break $v$ the groups $P^v$ and $P^{v+}$ differ, and Theorem~\ref{thm:taylor} distinguishes the two fixed fields at the same weight $v$. Boundedness of the weighted valuations characterizes $L^{P^{v+}}$, and their divergence to $+\infty$ characterizes $L^{P^v}$.

\subsection{Families with linear descent}\label{sec:intro-descent}
To compare different extensions we impose an arithmetic condition. Fix $p$ and integers $l,j_0\ge1$. The \emph{linear descent hypotheses} require a finite field $E$ of characteristic $p$, a faithful representation $\rho:P\hookrightarrow\GL_l(E)$, a valuation-preserving automorphism $\sigma$ of $L$ with $\sigma(k)=k$, $\sigma(t)=t$ acting on $\overline{\mathbb F}_p\subset k$ by the $p^{j_0}$-power map, and a matrix $C\in\GL_l(E)$ such that
\begin{equation}\label{eq:linear-conjugacy}
 \rho(\sigma g\sigma^{-1})=C\rho(g)C^{-1}\qquad(g\in P).
\end{equation}
Since $\sigma$ preserves $K$ by continuity, it normalizes $P$. Equation~\eqref{eq:linear-conjugacy} is linear conjugacy, \emph{not} conjugacy after applying Frobenius to the entries of $\rho(g)$. The fields $k$ and $E$, the group and the action of $\sigma$ on transcendental constants may vary. A set of real numbers, or a family of sets ordered by inclusion, satisfies the \emph{descending chain condition} (DCC) if it contains no infinite strictly decreasing sequence.

\begin{theorem}\label{thm:dcc}
Under the linear descent hypotheses, without a bound on $D_P$, the values of $D_P$, of $b$, and of $r_m$ for each fixed $m$ satisfy DCC. Allow $p,l,j_0$ to range over finite sets and $h$ over bounded positive integers. The set of all finite sums, including the empty sum, of terms
\begin{equation}\label{eq:contribution}
 1-\frac1h+\frac{D_P}{h}
\end{equation}
also satisfies DCC. Every fixed real translate of this set has a least positive element if it has any positive elements.
\end{theorem}

The term \eqref{eq:contribution} is the normalized different of $L$ over $K_0$ when $K/K_0$ is totally tamely ramified of degree $h$, whether or not $L/K_0$ is Galois (Corollary~\ref{cor:tame}). These are the local contributions to the Riemann--Hurwitz formula at a point whose inertia has a tame quotient of order $h$. A positive gap after translation is what is needed when the genus formula involves cancellation. In Example~\ref{ex:additive}, with $l=2$, $C=I$ and $D_P<2$, the values $D_P=2(1-p^{-n})$ occur for every $n\ge1$, and the bound on $h$ cannot be removed.

The proof of Theorem~\ref{thm:dcc} goes through an algebraic description of the upper groups. A \emph{labelled tuple} consists of an occurrence of a tuple $\mathbf a$ of length $q$ with entries in a field, together with an automorphism $\tau$ of that field. A \emph{difference polynomial} is a polynomial over $\Fp$ in finitely many of the $\tau^\nu(a_i)$, $\nu\in\mathbb Z$. On a collection of labels, the \emph{relatively closed sets} are the simultaneous zero sets of systems of difference polynomials. Repeated occurrences are allowed.

\begin{theorem}\label{thm:equations}
Impose the linear descent hypotheses, and fix $D\ge0$ with $D_P\le D$. Put
\[
 M=\lceil(p+l)^l(1+D)\rceil,\qquad S=\{1\le n\le M:p\nmid n\},
 \qquad q=l^2(2+j_0|S|).
\]
There is a construction of labels of length $q$, with $\tau=\Frob_p^{j_0}\circ(\sigma|_k)^{-1}$ where $\Frob_p$ is the $p$-power map of $k$, for which all the following loci on the realized labels are relatively closed and each has a finite defining subsystem:
\[
 a(v)\le m,\qquad r_m\le c,\qquad D_P\le c
 \qquad(v\ge0,\ m\ge1\text{ integral},\ c\in\mathbb R).
\]
The same labels work for all the tests. Their closed sets satisfy DCC. A negative cap gives an empty family.
\end{theorem}

The labels are constructed in Lemma~\ref{lem:tuple}. Since each locus of Theorem~\ref{thm:equations} is a zero set, labels at which the same difference polynomials vanish have the same values of $a(v)$, $r_m$ and $D_P$. The finiteness of defining subsystems in Theorem~\ref{thm:equations} concerns systems of minors, not a truncation of the Taylor test for individual elements, which is impossible by the example after Theorem~\ref{thm:taylor}.

\subsection{Method of proof}
Theorem~\ref{thm:taylor} requires no descent. Its proof rests on an exact computation for a uniformizer $\pi$. Write $t=f(\pi)$ and let $\Delta=\gamma\pi-\pi$ be a displacement of largest valuation. After rescaling $u$ by $f'(\pi)\Delta/t$, whose valuation is exactly the last upper break $b$, the Taylor map becomes substitution of $\pi+\Delta\tilde\Psi$ for $\pi$, where $\tilde\Psi$, the compositional inverse of an integral power series whose reduction is a nonlinear polynomial, has infinitely many unit coefficients. This gives the bound $v_t(D_jy)+bj\ge v_t(y)$ on $L$ and equality for $\pi$ along an infinite sequence. The criterion follows on passing to the Galois closure $M_x$ of $x$ and using the compatibility of upper numbering with quotients.

For Theorem~\ref{thm:equations} we first produce a matrix whose entries generate $L$ and whose Taylor coefficients are controlled by the labels. The representation gives a matrix $X$ over $L$ with $gX=X\rho(g)$ and $\phi(X)=UX$, where $\phi$ is Frobenius on the coefficients and $U$ is brought to a reduced form with poles of bounded order. A rigidity property of the reduced form shows that $\sigma$ transforms $U$ by a constant conjugation, so that all Frobenius twists of $U$ are difference polynomials in a tuple of length $q$. An ordered infinite product of these twists, taken in Hahn series, is a second solution of the same equation and has the required coefficients. We recover the orders of the upper groups by testing dimensions of invariant polynomial spaces rather than by listing possible groups, and Theorem~\ref{thm:taylor} turns these dimensions into the vanishing of minors. A basis argument for difference equations on zero sets converts even infinite systems into finite tests and gives the chain condition. The uncapped threshold assertion of Theorem~\ref{thm:dcc} needs a quotient construction, because a bound on $r_m$ is not a bound on the original different. The quotient by $P^{r_m+}$ has linear descent in bounded dimension and normalized different at most $1+r_m$.

\subsection{Relation to previous work}
The ramification groups, the Herbrand function and the different are those of Serre \cite[Chs.~III--IV]{Serre}. The chain condition is proved by an adaptation of the one-operator basis method of Ritt and Raudenbush \cite[\S\S7, 10--12]{RR}. Their basis theorem concerns perfect difference ideals. We work instead with zero sets of tuples in varying fields with varying automorphisms, and obtain finite defining systems for zero sets rather than finite generation of ideals. The companion paper \cite{companion-bounds} on uniform bounds for classes of curve correspondences uses the chain condition (Theorems~\ref{thm:dcc} and~\ref{thm:equations}), the formula for the different (Lemma~\ref{lem:different}) and the formula for the different of a tower (Corollary~\ref{cor:tame}).

\subsection{Organization}
Section~\ref{sec:quotients} gives the valuation formulas for quotients and the different, and Section~\ref{sec:taylor} proves Theorem~\ref{thm:taylor}. Sections~\ref{sec:tuple}--\ref{sec:orders} construct the tuple and the generating matrix under linear descent and express the order conditions by difference equations. Section~\ref{sec:basis} proves the basis theorem, Section~\ref{sec:sublevels} proves Theorem~\ref{thm:equations}, and Section~\ref{sec:thresholds} removes the cap and proves Theorem~\ref{thm:dcc}. Section~\ref{sec:examples} contains examples.

\section{Coordinates, quotients and differents}\label{sec:quotients}

We give the valuation formulas that relate quotient extensions to upper numbering, for $L/K$ as in the introduction.

\begin{lemma}\label{lem:coordinates}
Let $\pi$ be a uniformizer of $L$. Then $L=k((\pi))$, $\cO_L=\cO_K[\pi]$, and $i(g)$ is the minimum of $v_L(gy-y)$ over $y\in\cO_L$. The groups $P_x$ are normal in $P$ and independent of $\pi$, and $P^{\varphi_P(x)+}=\{g:j(g)>x\}$ for $x\ge0$. In particular $P^{0+}=P$, the function $a$ is right-continuous and eventually one, the minima $r_m$ exist, and for $P\ne1$ one has $P^b\ne1$ and $P^{b+}=1$.
\end{lemma}

\begin{proof}
The first $e$ powers of $\pi$ starting with $1$ have distinct valuations modulo $\mathbb Z$ for $v_t$. Thus they form a $K$-basis, with
\[
 v_t\Bigl(\sum_{i=0}^{e-1}a_i\pi^i\Bigr)=\min_i\bigl(v_t(a_i)+i/e\bigr).
\]
This gives the integral basis and completeness by coordinates. Reduction and successive division by $\pi$ give the series expansions. Integral elements are exactly those integral over $\cO_K$, since multiplication on the finite free integral lattice gives a monic equation and a negative valuation would give a unique lowest term in it. Hence $P$ preserves this ring, its maximal ideal and the valuation. Integral differences $gy-y$ are divisible by $g\pi-\pi$, and $\pi$ realizes the minimum. Thus $P_x$ is the kernel of the action modulo $\pi^{\lceil x\rceil+1}$, independent of the uniformizer.

The homomorphism $g\mapsto\overline{g\pi/\pi}$ into $k^\times$ is trivial, as $k^\times$ has no nontrivial elements of $p$-power order. Hence $P_1=P$. The continuous piecewise linear $\varphi_P$ has slopes at least $1/e$, so is invertible onto $[0,\infty)$. At $v=\varphi_P(x)$ the group $P^{v+}=\bigcup_{y>x}P_y$ is $\{g:j(g)>x\}$. This proves right continuity, existence of the minima, and, for $P\ne1$, $b=\varphi_P(r)$ with $r=\max_{g\ne1}j(g)\ge1$, so that $P^b=P_r\ne1=P^{b+}$.
\end{proof}

\begin{lemma}\label{lem:quotients}
For $N\triangleleft P$, the field $L^N$ is totally ramified Galois over $K$ with group $Q=P/N$. The images of $P^v$ and $P^{v+}$ in $Q$ are $Q^v$ and $Q^{v+}$ respectively, for all real $v\ge0$.
\end{lemma}

\begin{proof}
By Galois correspondence $[L^N:K]=e/n$, $n=|N|$. The norm $\pi_N=\prod_{h\in N}h\pi$ has $v_t(\pi_N)=n/e$, so the basis calculation of Lemma~\ref{lem:coordinates} makes it a uniformizer, with $v_{L^N}=v_L/n$ on $L^N$ and $\cO_{L^N}=\cO_K[\pi_N]$. For $g\notin N$, form $\mu_N(X)=\prod_{h\in N}(X-h\pi)\in\cO_{L^N}[X]$. All coefficients of $\mu_N-g\mu_N$ are divisible by $\pi_N-g\pi_N$, and its constant term is $(-1)^n(\pi_N-g\pi_N)\ne0$. At $g\pi$ the constant term uniquely minimizes the valuation. Since $(g\mu_N)(g\pi)=0$, comparison with the product and $Ng=gN$ give
\[
 n\,i_{L^N}(\bar g)=v_L(\mu_N(g\pi))=\sum_{h\in N}i(gh).
\]
Choose the representative $g$ maximizing $j(g)$ in its coset. In $gh\pi-\pi=g(h\pi-\pi)+(g\pi-\pi)$ unequal valuations give the minimum and a tie cannot increase it by maximality. Thus, writing $N_z=N\cap P_z$,
\[
 i_{L^N}(\bar g)-1=\frac1n\sum_{h\in N}\min\bigl(j(g),j(h)\bigr)=\frac1n\int_0^{j(g)}|N_z|\,dz=\varphi_N(j(g)).
\]
The coset meets $P_x$ if and only if $j(g)\ge x$, equivalently $\bar g\in Q_{\varphi_N(x)}$, and the identity coset always meets it. Hence $|P_x|=|N_x||Q_{\varphi_N(x)}|$. Integration on linear pieces gives $\varphi_P=\varphi_Q\circ\varphi_N$. This proves the first assertion about images, and taking unions over $w>v$ proves the second.
\end{proof}

\begin{lemma}\label{lem:different}
Let $\mu$ be the minimal polynomial of $\pi$ over $K$. Then $\Diff_{L/K}=\mu'(\pi)\cO_L$, and $z=\pi^{e-1}/\mu'(\pi)$ has trace one and $v_t(z)=(e-1)/e-D_P$. Moreover
\begin{equation}\label{eq:different}
 D_P=\frac1e\sum_{g\ne1}i(g)
 =1-\frac1e+\int_0^\infty\Bigl(1-\frac1{a(v)}\Bigr)\,dv\le 1+b.
\end{equation}
\end{lemma}

\begin{proof}
The monic $\mu=\prod_g(X-g\pi)$ is integral. Interpolating a polynomial $F$ of degree $<e$ at the roots $g\pi$ and comparing coefficients of $X^{e-1}$ gives
\[
 \Tr_{L/K}\bigl(F(\pi)/\mu'(\pi)\bigr)=\sum_{g\in P}F(g\pi)/\mu'(g\pi)=[X^{e-1}]F.
\]
Indeed the interpolation polynomials are $\mu(X)/((X-g\pi)\mu'(g\pi))$, and evaluation at the distinct roots diagonalizes multiplication after scalar extension. Pairing $\pi^i/\mu'(\pi)$ with $\pi^h$, $0\le i,h<e$, gives integral entries by reduction modulo $\mu$, zero for $i+h<e-1$ and one for $i+h=e-1$. Reversing columns gives a unit determinant, proving the dual lattice and trace claims. The product for the derivative gives the first sum in \eqref{eq:different}. Subtracting one from each $i(g)$ leaves $\int_0^\infty(|P_x|-1)\,dx$. Change variables by $v=\varphi_P(x)$, whose slope is $|P_x|/e$ off the jumps. This gives \eqref{eq:different}, with the separate term $1-1/e$, and the integrand vanishes from $b$ onwards.
\end{proof}

\section{The exact Taylor scale}\label{sec:taylor}

We prove Theorem~\ref{thm:taylor}. Boundedness and decay at the boundary of a Taylor disc account for the two groups at an upper break.

\begin{lemma}\label{lem:taylor-map}
The Taylor map $T_u$ exists and is unique, commutes with $P$, restricts to the corresponding map of each normal intermediate extension, and satisfies $v_t(D_jy)\ge v_t(y)$ for $y\in K$.
\end{lemma}

\begin{proof}
On $K$ put $D_j(\sum_a c_at^a)=\sum_a\binom aj c_at^a$, reducing integral binomial coefficients also for negative $a$. This gives the bound and a homomorphism by Laurent polynomial substitution and coefficientwise limits. Apply it to the coefficients of $\mu$ in Lemma~\ref{lem:different}. To lift the root $\pi$ modulo $u$, the new coefficient in each positive degree enters with multiplier $\mu'(\pi)\ne0$. This yields a unique root, hence the homomorphism on $K[X]/(\mu)$. Conjugation by $g\in P$ produces the same lift by uniqueness. The same recursion for an intermediate generator is unique even in $L[[u]]$, proving restriction.
\end{proof}

\begin{lemma}\label{lem:exact-scale}
Suppose $P\ne1$. Choose $\gamma\ne1$ with $j(\gamma)=r=\max_{g\ne1}j(g)$ and set $\Delta=\gamma\pi-\pi$. Then
\begin{equation}\label{eq:sharp}
 v_t(D_jy)+bj\ge v_t(y)\quad(y\in L,\ j\ge0),\qquad
 v_t(D_j\pi)+bj=v_t(\Delta)\quad\text{for infinitely many }j>0.
\end{equation}
\end{lemma}

\begin{proof}
Write $t=f(\pi)$ with $f\in k[[X]]$ of order $e$. In $\cO_L[[X]]$,
\[
 f(X)-t=\Omega(X)\prod_g(X-g\pi),\qquad \Omega(0)\in\cO_L^\times.
\]
For an integral series $\sum c_mX^m$ and $\alpha$ of positive valuation, subtracting the value at $\alpha$ and dividing by $X-\alpha$ gives in degree $i$ the convergent sum $\sum_{m>i}c_m\alpha^{m-1-i}$. Divide successively at the distinct roots $g\pi$, and the other roots persist. Reduction gives $f(X)=\overline\Omega(X)X^e$, so $\Omega(0)$ is a unit. Thus $f'(\pi)=\Omega(\pi)\prod_{g\ne1}(\pi-g\pi)\ne0$. Put $\kappa=f'(\pi)\Delta/t$. Each $g\ne1$ lies in $P_i$ exactly for $0\le i\le j(g)$, so
\[
 v_t(\kappa)=\frac{\sum_{i=0}^r(|P_i|-1)+r+1-e}{e}
 =\frac1e\sum_{i=1}^r|P_i|=b.
\]
Normalize the forward parameter change by
\[
 \Psi(Y)=\frac{f(\pi+\Delta Y)-t}{f'(\pi)\Delta}
 =Y\frac{\Omega(\pi+\Delta Y)}{\Omega(\pi)}
 \prod_{g\ne1}\Bigl(1+\frac{\Delta}{\pi-g\pi}Y\Bigr).
\]
Substitution converges in each coefficient since $v_t(\pi)>0$. The ratio of $\Omega$-values reduces to $1$ since positive degrees contain powers of $\Delta$. All factors are integral by maximality of $r$, and the factor for $\gamma$ is $1-Y$. Thus $\Psi$ has zero constant and linear coefficient one, and $\overline\Psi$ is a polynomial with linear coefficient one and a root at $1$, hence nonlinear. Recursion gives $\tilde\Psi\in\omega\cO_L[[\omega]]$ with $\Psi(\tilde\Psi(\omega))=\omega$. Infinitely many coefficients of $\tilde\Psi$ are units, since otherwise $\overline{\tilde\Psi}$ would be a polynomial, impossible by the degree of $\overline\Psi\circ\overline{\tilde\Psi}$.

Set $\pi_*(\omega)=\pi+\Delta\tilde\Psi(\omega)$, so that $f(\pi_*)=t(1+\kappa\omega)$. The series $\pi_*/\pi$ and all its integer powers are integral with constant term one. For $y=\sum_{a\ge a_0}c_a\pi^a$ with $c_{a_0}\ne0$, each summand of $\sum c_a\pi_*^a$ has all coefficient valuations at least $a/e$. Thus substitution converges coefficientwise and is a homomorphism by truncation and finite convolution, with every coefficient of valuation at least $v_t(y)$. On $K$ it agrees with $T_u$ followed by $u=\kappa\omega$, first on Laurent polynomials and then by these bounds and Lemma~\ref{lem:taylor-map}. Simple-root uniqueness gives agreement on $L$. Comparing the coefficient $\kappa^jD_jy$ proves the bound, and for $y=\pi$, $j>0$, this coefficient is $\Delta[\omega^j]\tilde\Psi$, proving sharpness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:taylor}]
Fix $v\ge0$. The series $\sum c_ju^j$ over $L$ with $v_t(c_j)+vj$ bounded below form a subring. Those with $v_t(c_j)+vj\to+\infty$ also form a subring, because in each convolution of degree $j$ one index is at least $j/2$, and the other factor has a uniform weighted lower bound. The first ring contains $T_uK$ for all $v\ge0$, and the second for $v>0$. If $T_u x$ belongs to the relevant ring, so do all its conjugates by Lemma~\ref{lem:taylor-map} and valuation invariance, hence so does all of $M_x=K[gx:g\in P]$. This algebra is a field, since multiplication by a nonzero element is injective, hence surjective in finite dimension. It is Galois over $K$ by $P$-stability.

If $M_x\ne K$, apply \eqref{eq:sharp} in $M_x$. For $v<b_{M_x}$ its uniformizer violates boundedness along the infinite sharp subsequence, and at $v=b_{M_x}$ it violates decay. For $v\ge b_{M_x}$ every weighted coefficient for $x$ has valuation at least $v_t(x)$, with equality at $j=0$, and for $v>b_{M_x}$ there is decay. By normality, either upper group fixes $x$ if and only if it fixes all of $M_x$. By Lemma~\ref{lem:quotients} this happens for $P^{v+}$ precisely at $v\ge b_{M_x}$ and for $P^v$ precisely at $v>b_{M_x}$. The case $M_x=K$, including $x=0$, follows from Lemma~\ref{lem:taylor-map}. Decay at the modulus $\rho_0^v$ is precisely convergence there, by completeness and the ultrametric inequality. At $v=b_{M_x}$ the weighted valuations for $x$ do not tend to infinity, so they are bounded above on a subsequence, ruling out convergence at every larger modulus.
\end{proof}

For real $c_0$ with $v_t(x)\ge-c_0$, the test for $L^{P^{v+}}$ is thus $v_t(D_jx)\ge-c_0-vj$ for \emph{every} $j\ge0$. No uniform truncation works for all integral $x$ at $0\le v<b$. Given $j_1$, take $p^a>j_1$ and $x=\pi^{p^a}$. All $D_jx$ with $0<j\le j_1$ vanish by Frobenius, but the stabilizer of $x$ is trivial. The decay test cannot include $v=0$, since $T_u(t^{-1})=t^{-1}(1+u)^{-1}$ has every coefficient of valuation $-1$.

\section{A finite tuple from linear descent}\label{sec:tuple}

We describe the coefficients needed for all upper ramification tests by one tuple of bounded length. In this section and the next two we assume the hypotheses of Theorem~\ref{thm:equations}. Tensor products are over $\Fp$. On a field tensored with $E$ let $\phi$ be $p$-power on the first factor and the identity on $E$, and let $g\in P$ and $\sigma$ act only on the first factor. The pole of a matrix is the maximum of zero and the negatives of the scalar valuations of its coordinates in an $\Fp$-basis of $M_l(E)$. Put
\[
 \cR=\spn_E\{\rho(g)-I:g\in P\}\subseteq M_l(E).
\]

\begin{lemma}\label{lem:radical}
Every nonzero finite-dimensional module for a finite $p$-group over a field of characteristic $p$ has a nonzero fixed vector. The space $\cR$ is an algebra normalized by $C$, with $\cR^l=0$. There is $X_0\in I+L\otimes\cR$ with $gX_0=X_0\rho(g)$ such that $U^{(0)}=\phi(X_0)X_0^{-1}\in I+K\otimes\cR$ has pole at most $(p+l-1)D$.
\end{lemma}

\begin{proof}
In a nontrivial $p$-group, counting conjugacy classes gives a center of order divisible by $p$, and powering gives a central $h$ of order $p$. The kernel of $h-I$ is nonzero since $(h-I)^p=0$. It is stable, so induction on the quotient by $\langle h\rangle$ gives a fixed vector, starting with the trivial group. Repeating on quotients by fixed lines gives a full flag over $E$ lowered by each $\rho(g)-I$. Thus all products of length $l$ vanish. Expanding a product of two generators shows it is in the span, and \eqref{eq:linear-conjugacy} permutes the generators by conjugation.

Changes of this basis preserve pole bounds, multiplication adds them by the constant structure coefficients, and $\phi$ multiplies them by $p$. With $z$ as in Lemma~\ref{lem:different} put
\[
 X_0=\sum_{g\in P}g(z)\rho(g)^{-1}=I+\sum_g g(z)\bigl(\rho(g^{-1})-I\bigr).
\]
Reindexing gives the right action. The pole of $X_0$ is at most $D$, and its inverse is the geometric series in $-(X_0-I)$ through degree $l-1$. Since $\phi$ fixes $\rho(g)$, $U^{(0)}$ is invariant and lies over $K$ by expansion in a constant basis. Combining the two pole bounds proves the estimate.
\end{proof}

\begin{lemma}\label{lem:reduced}
There is $X\in I+L\otimes\cR$ with $gX=X\rho(g)$ and
\begin{equation}\label{eq:reduced}
 \phi(X)=UX,\qquad U=I+\sum_{n\in S}U_nt^{-n},\qquad U_n\in k\otimes\cR.
\end{equation}
If two matrices $U,U'$ of this reduced form and $B\in I+K\otimes\cR$ satisfy $\phi(B)U=U'B$, then $B\in I+\cR$.
\end{lemma}

\begin{proof}
Split $\cR^i=\mathcal C_i\oplus\cR^{i+1}$ over $E$ for $1\le i<l$, using $\Fp$-bases of the $\mathcal C_i$. Starting from $X_0$, at step $i$ multiply the current solution on the left by $I+\xi_i$ with $\xi_i\in K\otimes\mathcal C_i$. This preserves the right action and changes the current equation matrix by
\[
 U\longmapsto (I+\phi\xi_i)U(I+\xi_i)^{-1}\equiv U+\phi\xi_i-\xi_i
 \pmod {K\otimes\cR^{i+1}},
\]
because products of the correction with any other radical factor vanish in this quotient. In each scalar coordinate of the layer, cancel the regular part $-h$ by solving $y^p-y=h$, using algebraic closedness on the constant term and $-\sum_{a\ge0}h_+^{p^a}$ for the positive part $h_+$, convergent with difference $h_+$ by telescoping. To cancel a remaining term $\alpha t^{-pn}$, add $\zeta t^{-n}$ to the correction with $\zeta^p=-\alpha$. The new term $-\zeta t^{-n}$ has smaller pole. Process divisible indices in descending order. This terminates without changing earlier layers. If the current pole bound is $c_1$, the correction has pole at most $c_1$, so the next bound is $pc_1+c_1+(l-1)c_1=(p+l)c_1$. The final bound is at most $(p+l)^{l-1}(p+l-1)D\le M$.

For rigidity write $B=I+\xi$, $U=I+\Upsilon$ and $U'=I+\Upsilon'$. Then
\[
 \phi\xi-\xi=\Upsilon'-\Upsilon+\Upsilon'\xi-(\phi\xi)\Upsilon.
\]
In layer $i$ the products on the right involve only components of $\xi$ in layers $<i$. If these are $\phi$-fixed constants, only negative powers with prime-to-$p$ pole indices occur on the right. A scalar component of $\xi$ in layer $i$ with pole $n>0$ would give leading pole $pn$ on the left. Hence each component is regular and its difference is zero. The roots of $y^p-y$ lie in $\Fp$, giving the induction from $i=1$. When $\cR=0$ both constructions are trivial.
\end{proof}

\begin{lemma}\label{lem:tuple}
There is $C'\in\GL_l(E)$ with $\sigma U=C'U(C')^{-1}$. Fix an embedding $\iota:E\hookrightarrow k$, available as $k$ is algebraically closed, and write $\ev(a\otimes c)=a\iota(c)$ on each scalar extension containing $k$. Set
\begin{equation}\label{eq:tuple}
 A_{i,n}=\ev(\phi^i U_n)\quad(i\in\mathbb Z),\qquad C_*=\iota(C'),\qquad
 \mathbf a=\bigl(C_*,C_*^{-1},(A_{i,n})_{0\le i<j_0,\ n\in S}\bigr).
\end{equation}
These entries give the length $q$ of Theorem~\ref{thm:equations}. For each $i$ and $n$, every entry of $A_{i,n}$ is a fixed difference polynomial in this tuple, for $\tau=\Frob_p^{j_0}\circ(\sigma|_k)^{-1}$.
\end{lemma}

\begin{proof}
From \eqref{eq:linear-conjugacy},
\[
 g\sigma(X)=\sigma(X)\rho(\sigma^{-1}g\sigma)=\sigma(X)C^{-1}\rho(g)C.
\]
Consequently $Y=C\sigma(X)C^{-1}$ has $gY=Y\rho(g)$ and $B=YX^{-1}\in I+K\otimes\cR$ by invariance and normalization. The matrix $\phi(Y)Y^{-1}=C\sigma(U)C^{-1}$ is reduced because $\sigma$ preserves $k$ and fixes $t$. Lemma~\ref{lem:reduced} gives $B\in I+\cR$ and $C\sigma(U)C^{-1}=BUB^{-1}$. Thus $C'=C^{-1}B$ works.

On $k\otimes E$ the map $\phi$ is invertible, and $\phi^{i+j_0}=(\tau\otimes1)\phi^i\sigma$ since automorphisms commute with Frobenius. The automorphism $\tau$ fixes $\overline{\mathbb F}_p$, so $\ev\circ(\tau\otimes1)=\tau\circ\ev$. Applying the identity to $U_n$ gives
\[
 A_{i+j_0,n}=C_*\tau(A_{i,n})C_*^{-1},\qquad
 A_{i+aj_0,n}=C_*^a\tau^a(A_{i,n})C_*^{-a}\quad(0\le i<j_0,\ a\in\mathbb Z).
\]
Here $\tau$ fixes $C_*$ and its inverse, both in \eqref{eq:tuple}. Either sign of $a$ uses only polynomial operations, and the finite translates needed depend on $i$.
\end{proof}

\section{A generating matrix and its Taylor coefficients}\label{sec:matrix}

We construct a matrix whose entries generate $L$ and express its Taylor coefficients in terms of the tuple.

\begin{lemma}\label{lem:hahn}
Let $\mathcal H=k((t^{\mathbb Q}))$ be the field of series with well-ordered rational support. In $\mathcal H\otimes E$, the coefficientwise product
\begin{equation}\label{eq:product}
 X_* = \prod_{i\ge1}^{\longrightarrow}\phi^{-i}U,
\end{equation}
with increasing indices from left to right, is defined and satisfies $\phi(X_*)=UX_*$. There is a valuation-preserving embedding of $L$ over $K$ into $\mathcal H$ in which $X_*=XQ$ for some $Q\in I+\cR$. In particular the entries of $W=\ev X_*$ generate $L$, the pole of $W$ is at most $B_0=(l-1)M$, and
\[
 gW=W\rho_*(g),\qquad \rho_*(g)=\iota(Q^{-1}\rho(g)Q).
\]
For each rational $s$, the entries of $[t^s]W$ are uniform difference polynomials in \eqref{eq:tuple}.
\end{lemma}

\begin{proof}
A sequence in a well-ordered support has a nondecreasing subsequence, by taking successive tail minima. For finitely many supports, extracting these subsequences in each coordinate rules out an infinite strictly decreasing sequence of sums and infinitely many distinct presentations of one sum, since nondecreasing coordinates with fixed sum are constant. This proves well-ordering and finite convolution, and justifies regrouping. Nonzero series multiply by their leading terms at the least exponent. After factoring off the leading term, invert $1+h$ with $h$ of positive least exponent by the geometric series, since below any bound only finitely many powers contribute. This proves the field properties, with valuation the least exponent. The $p$-th power sends $\sum c_st^s$ to $\sum c_s^pt^{ps}$, since nonconstant tuples in the coefficient convolution cancel in cyclic orbits. It is invertible by perfection and scaling the support by $1/p$. Apply it in first-factor coordinates.

Besides the identity, \eqref{eq:product} consists of the words
\[
 (\phi^{-i_1}U_{n_1})\cdots(\phi^{-i_a}U_{n_a})\,
 t^{-\sum_{h=1}^a n_h p^{-i_h}},\qquad
 1\le a<l,\quad 1\le i_1<\cdots<i_a,\quad n_h\in S.
\]
Longer products vanish. The letters $-np^{-i}$ form a finite union of increasing sequences, and a letter determines $n,i$ because $p\nmid n$. The argument on sums gives well-ordered support and finitely many words for each exponent, independent of specialization. Every pole is at most $aM$. Applying $\phi$ shifts all indices down by one, inserting $U$ on the \emph{left}. Projection replaces each coefficient factor by $A_{-i_h,n_h}$, so Lemma~\ref{lem:tuple} gives the polynomial assertion.

Embed $L=K[\pi]$ over $K$ into an extension field of $\mathcal H$ by adjoining a root of an irreducible factor over $\mathcal H$ of the minimal polynomial. In that field tensored with $E$,
\[
 \phi(X^{-1}X_*)=(UX)^{-1}UX_*=X^{-1}X_*.
\]
Expand $X^{-1}X_*-I$ in an $\Fp$-basis of $\cR$. Every scalar coordinate satisfies $y^p=y$, so $Q=X^{-1}X_*\in I+\cR$. Thus $X_*$ lies over $L$, and the action formula follows since $P$ fixes $k$. As $W$ is invertible and $\rho_*$ faithful, the pointwise stabilizer of its entries is trivial, and Galois correspondence gives $K(W)=L\subseteq\mathcal H$. Integral elements have nonnegative Hahn valuation by their monic equations over $k[[t]]$, and units have valuation zero by inversion. Since $t/\pi^e$ is a unit, $\pi$ has Hahn valuation $1/e$, so the embedding is isometric.
\end{proof}

\begin{lemma}\label{lem:coefficients}
For each $F\in\Fp[Y_{ab}:1\le a,b\le l]$ of degree at most $d$, each $s\in\mathbb Q$ and each $j\ge0$,
\begin{equation}\label{eq:coefficients}
 v_t(F(W))\ge-d B_0,\qquad [t^s][u^j]T_u(F(W))
 \text{ is a uniform difference polynomial in \eqref{eq:tuple}.}
\end{equation}
\end{lemma}

\begin{proof}
Extend $T_u$ to $L\otimes E$ fixing the second factor. It commutes with $\phi$ if $\phi(u)=u^p$, by multiplicativity on the first factor. Write
\[
 Z=T_u(X_*)X_*^{-1}=T_u(X)X^{-1},\qquad Z_j=[u^j]Z.
\]
The equality uses the constant $Q$, and the right action and equivariance show that $Z$ is defined over $(K\otimes E)[[u]]$. Applying Taylor substitution to \eqref{eq:reduced} gives $\phi(Z)U=(T_u U)Z$, hence
\[
 Z_0=I,\qquad Z=(T_u U)^{-1}\phi(Z)U.
\]
The inverse is the geometric series through degree $l-1$ in $-(T_uU-I)$, where
\[
 T_u U=I+\sum_{n\in S}U_nt^{-n}(1+u)^{-n}.
\]
For $j>0$ only the $\phi(Z_h)$ with $h\le\lfloor j/p\rfloor<j$ enter on the right. Inductively $Z_j$ is a polynomial in $t^{-1}$ of degree at most $d_j$, with $d_0=0$ and nondecreasing $d_j=lM+p d_{\lfloor j/p\rfloor}$. Before projection its coefficients are sums of products of the $\phi^iU_n$ with prime-field factors, since $\phi$ increases each index by one and multiplies exponents by $p$. After projection they are difference polynomials by Lemma~\ref{lem:tuple}.

Since $T_u$ fixes $\iota(E)$, $[u^h]T_u(W)=\ev(Z_h)W$. For each monomial of $F$ split $j$ among its factors, then choose among the finitely many integer shifts from the $\ev(Z_h)$. The requested exponent requires a prescribed sum of at most $d(l-1)$ letters of Lemma~\ref{lem:hahn}. There are finitely many words, splittings and matrix indices, independent of coefficient vanishing. This proves uniformity, and the valuation bound follows by products and sums.
\end{proof}

\section{Recovering the group orders}\label{sec:orders}

We recover subgroup orders from dimensions of spaces of invariant polynomials, which avoids choosing generators as the extension varies.

\begin{proposition}\label{prop:orders}
For each real $v\ge0$ and integer $m\ge1$, the order locus $a(v)\le m$ is relatively closed on the labels \eqref{eq:tuple}.
\end{proposition}

\begin{proof}
Let $V_d=k[Y_{ij}]_{\le d}$ in $l^2$ matrix variables, with $n_d=\binom{l^2+d}{l^2}$ monomials. Write $R_d(g)f(Y)=f(Yg)$, so $R_d(g)R_d(h)=R_d(gh)$, with monomial-basis entries prime-field polynomials of degree at most $d$ in $g$. Let $H=\rho_*(P^{v+})$. For $w\in k^{n_d}$,
\[
 w\in V_d^H\quad\Longleftrightarrow\quad R_d(W)w\in (L^{P^{v+}})^{n_d}.
\]
Indeed applying $g\in P^{v+}$ to the right side gives $R_d(W)R_d(\rho_*(g))w$, and $R_d(W)$ is invertible. The coordinates of $R_d(W)w$ have valuation at least $-dB_0$. By \eqref{eq:taylor-criterion}, \eqref{eq:coefficients} and the isometry of Lemma~\ref{lem:hahn}, the fixed space is exactly the common kernel of the rows of
\begin{equation}\label{eq:rows}
 [t^s][u^j]T_u(R_d(W)),\qquad j\ge0,\quad s\in\mathbb Q,\quad s<-dB_0-vj.
\end{equation}
Here $T_u$ fixes $w$. The strict cutoff allows equality at the lower valuation bound, in particular at a jump. Thus $\dim V_d^H\ge c'$, for $1\le c'\le n_d$, is the vanishing of all minors of size $n_d-c'+1$ of the stacked rows. Even for infinitely many rows, excess rank has a finite independent witness.

To convert dimension into order, choose $d$ with $m n_{d+m}<(m+1)n_d$, possible since $n_{d+m}/n_d=\prod_{i=1}^{l^2}(1+m/(d+i))\to1$. For any linear retraction $\pr:V_d\to V_d^H$ the map $w\mapsto(\pr R_d(h)w)_{h\in H}$ is injective, since its kernel is stable without nonzero fixed vectors, hence zero by Lemma~\ref{lem:radical}. Thus $n_d\le |H|\dim V_d^H$.

If $|H|>m$, choose distinct $h_0,\ldots,h_m$ in $H$. For each $i$ form $f_i\in V_m$ with $f_i(h_j)=\delta_{ij}$, by multiplying, for each $j\ne i$, an affine coordinate function equal to one at $h_i$ and zero at $h_j$. The map
\[
 (V_d^H)^{m+1}\longrightarrow V_{d+m},\qquad (g_i)\longmapsto\sum_i f_i g_i
\]
is injective, since translating a relation by the $h_j$ gives coefficient matrix $(f_i(Yh_j))_{j,i}$, the identity at $Y=I$, thus invertible over $k(Y)$. Hence $(m+1)\dim V_d^H\le n_{d+m}$. Combining bounds yields
\[
 a(v)=|H|\le m\quad\Longleftrightarrow\quad \dim V_d^H\ge\lceil n_d/m\rceil,
\]
and the result follows from \eqref{eq:rows}.
\end{proof}

\section{A relative difference basis theorem}\label{sec:basis}

We prove a finite basis theorem for zero sets of equations in tuples and their translates, adapting the method of Ritt and Raudenbush \cite[\S\S7, 10--12]{RR} to the union of the vanishing ideals of a descending chain of zero sets.

\begin{proposition}\label{prop:basis}
On any collection $\cX$ of labels of fixed finite length $q$ over fields of characteristic $p$, with one field automorphism per label, the relatively closed sets are the closed sets of a topology and satisfy DCC. Any defining system has a finite subsystem with the same zeros on $\cX$. From any infinite sequence of occurrences one can extract an infinite subsequence such that every closed set containing infinitely many retained occurrences contains them all.
\end{proposition}

\begin{proof}
Intersections concatenate systems, and all pairwise products of two systems define the union of their zero sets because evaluation is in fields. The empty system and $1=0$ give the whole and the empty set. The case of length zero is immediate. Shift each polynomial to clear negative translates, which transforms its value by a power of the automorphism. Work now in
\[
 \mathcal P=\Fp[x_{i,\nu}:1\le i\le q,\ \nu\ge0],\qquad \Theta x_{i,\nu}=x_{i,\nu+1}.
\]
At a label with automorphism $\tau$, the evaluation of $\Theta f$ is $\tau$ of the evaluation of $f$. Thus the vanishing ideal $I(Z)$ of any subset $Z$ is stable under $\Theta$. For closed $Z$ we have $Z=V_{\cX}(I(Z))$, since $I(Z)$ contains the defining equations. One may replace the collection by the set of realized evaluation kernels in $\mathcal P$ without changing any comparison of closed sets.

Suppose $Z_1\supseteq Z_2\supseteq\cdots$ is not eventually constant. Then $J=\bigcup_n I(Z_n)$ is a nonzero proper $\Theta$-stable ideal. Indeed $J=0$ would force every $Z_n=\cX$, and $1\in J$ would force an empty tail.

We first construct a finite list of polynomials. Order the variables lexicographically by $(\nu,i)$. A nonconstant polynomial has as \emph{leader} its largest variable, as \emph{degree} its degree in that variable, as \emph{initial} the leading coefficient there, and as \emph{rank} the pair (leader, degree), ordered lexicographically. Call a polynomial \emph{reduced} relative to $f$ of rank $(y,d)$ if its degree in every $\Theta^a y$, $a\ge0$, is $<d$. The zero polynomial counts as reduced. Greedily take a nonzero polynomial of least rank in $J$ reduced relative to the entire list already chosen, until no such polynomial exists. There are no nonzero constants in $J$, and the ranks are well-ordered. The successive ranks strictly increase, because eligibility shrinks and equal rank violates the last reduction test. On repetition of a base index $i$ the new leader is a forward shift of the earlier one, so its degree is strictly smaller. Since there are only $q$ base indices, the list is finite, say $f_1,\ldots,f_{n_1}$. Write $y_i,d_i,h_i$ for its leaders, degrees and initials. The only element of $J$ reduced relative to the whole list is zero, and eligibility depends only on the previous ranks.

Away from the zeros of the initials every polynomial of the ideal can be reduced. For each $f\in J$ some product $h^*$ of forward shifts of the $h_i$, with repetitions and the empty product allowed, satisfies
\begin{equation}\label{eq:reduction}
 h^*f\in (\Theta^a f_i:1\le i\le n_1,\ a\ge0)
\end{equation}
as an ordinary ideal membership. Start with the remainder $F_0=f$. At any step take the greatest variable $y$ violating a reduction test, and among the $\Theta^a f_i$ with leader $y$ take one, $G$, of smallest degree $d$ there. Its initial is $h=\Theta^a h_i$, since shifting preserves the order and distinct monomials. If the current remainder $F_{\rm cur}$ has degree $d'\ge d$ and leading coefficient $\alpha$ in $y$, replace it by
\[
 hF_{\rm cur}-\alpha y^{d'-d}G.
\]
This lowers the degree in $y$ without increasing any degree in a larger variable, since $h$ and $G$ involve no larger variable and taking a coefficient of the remainder cannot increase those degrees. Repeating at $y$ until the degree is $<d$ removes all violations there. The greatest offending variables then strictly decrease, so the process ends. The remainders stay in $J$ and are congruent to the accumulated multiple of $f$ modulo the ideal in \eqref{eq:reduction}. Full reduction gives zero, which proves \eqref{eq:reduction}.

Take $n_0$ such that all $f_i\in I(Z_{n_0})$. Every label in $Z_{n_0}$ outside all the $V_{\cX}(h_i)$ annihilates every shifted $f_i$ but no shifted $h_i$. By \eqref{eq:reduction} it annihilates $J$, and so it lies in every $Z_n$. Thus the chain is stationary off these finitely many zero sets of initials.

For some $i_0\le n_1$ the chain $Z'_n=Z_n\cap V_{\cX}(h_{i_0})$, $n\ge n_0$, is not stationary, for otherwise the finitely many branches and the stationary complement would give stationarity. The union $J'$ of its vanishing ideals contains $J$ and $h_{i_0}$. This initial is nonzero, and it cannot be constant since the branch would then be empty. It has smaller leader than $f_{i_0}$ and is reduced relative to all earlier $f_i$, because extracting a coefficient in $y_{i_0}$ never increases any other degree and removes $y_{i_0}$ itself.

Compare the greedy rank lists for $J'$ and $J$. As long as the preceding ranks agree, at each position $i\le i_0$ the old $f_i\in J'$ is eligible under the same tests, so the new list cannot stop there and the new rank is at most the old one. If no earlier strict decrease occurs, $h_{i_0}$ forces one at position $i_0$. Thus the new rank list is strictly smaller lexicographically.

Pad finite lists by $+\infty$ forever, so that a proper extension is smaller. In an infinite strict descent the first entry eventually stabilizes by well-ordering, then the second, and so on. A stabilized $+\infty$ would force the entire list to be eventually constant. Otherwise the stabilized entries form an infinite sequence each of whose finite prefixes occurs in a greedy list. Some base index would then recur infinitely often with strictly decreasing positive degrees, which is impossible. The strict descent on successive branches therefore terminates. This proves the descending chain condition.

Finally, every nonempty family of closed sets has a minimal member, since otherwise one could choose an infinite descent. Choose a minimal zero set among finite subsystems of the given system. Adjoining any further equation cannot shrink it, proving the finite assertion. For the assertion on subsequences, take a minimal closed set containing infinitely many occurrences, and retain all occurrences in it. Intersecting it with any closed set containing infinitely many of those must leave the minimal set unchanged. This single choice works for all closed sets.
\end{proof}

\section{Sublevels and the role of the cap}\label{sec:sublevels}

In this section we prove Theorem~\ref{thm:equations}, in which the normalized different is bounded.

\begin{proof}[Proof of Theorem~\ref{thm:equations}]
Use all occurrences obtained by the choices in \eqref{eq:reduced} and \eqref{eq:tuple}. Proposition~\ref{prop:orders} gives the order loci. For $c\ge0$ the condition $r_m\le c$ is exactly $a(c)\le m$, by right continuity and monotonicity, and for $c<0$ the locus is empty.

Put $f_v=1-1/a(v)$. Each real sublevel of $f_v$ is empty, full or an order locus, so it is closed. Finite sums with nonnegative weights preserve closed sublevels. Discard zero weights, and if a sum exceeds a given bound at a point, choose strictly smaller real lower bounds for its terms whose sum still exceeds the bound. The strict superlevels at these lower bounds give an open neighborhood of the point. Suprema preserve closed sublevels by intersection. Since $a(0)=e$, equation \eqref{eq:different} gives
\begin{equation}\label{eq:riemann-sums}
 D_P=\sup_{\Lambda\ge1,\ n\ge0}\Bigl(f_0+2^{-n}\sum_{i=1}^{\Lambda2^n} f_{i2^{-n}}\Bigr),
\end{equation}
with both indices integral. Indeed, the right Riemann sums underestimate the integral on $[0,\Lambda]$ and differ from the left sums by $2^{-n}(f_0-f_\Lambda)$, since the integrand is nonincreasing. For each occurrence the integrand is eventually zero. This proves \eqref{eq:riemann-sums} and closedness, including the separate term $f_0$. Proposition~\ref{prop:basis} supplies DCC and the finite subsystems.
\end{proof}

\begin{corollary}\label{cor:capped}
At fixed $p,l,j_0,D$ the attained values of $D_P$ and of each $r_m$, in particular the last breaks, satisfy DCC. Without fixing $D$ the same holds for $D_P$.
\end{corollary}

\begin{proof}
A strictly decreasing sequence of attained values would give strictly decreasing closed sublevels, each inclusion being strict because of the occurrence at the preceding level. For $D_P$ a decreasing sequence supplies its own cap, its first term.
\end{proof}

\section{Small kernels, thresholds and sums}\label{sec:thresholds}

A bound on one threshold controls the ramification of the quotient by a small normal subgroup. This removes the bound on the different and proves Theorem~\ref{thm:dcc}.

\begin{lemma}\label{lem:small-kernel}
Let $E$ be any field, $l\ge1$ an integer, $H\le\GL_l(E)$ a finite subgroup, and $m\ge |H|$ an integer. For a matrix $Y=(Y_{ij})$ of indeterminates, let $R_A f(Y)=f(YA)$ denote right substitution. The pointwise stabilizer in $\GL_l(E)$ of $\mathcal V=E[Y_{ij}]_{\le m}^H$ under this action is precisely $H$. Consequently, for data satisfying the linear descent hypotheses and $N\triangleleft P$ stable under $\sigma$ with $|N|\le m$, the extension $L^N/K$ has linear descent with the same $p,j_0,E$ in some dimension between $1$ and $\binom{l^2+m}{l^2}$.
\end{lemma}

\begin{proof}
For $g\in\GL_l(E)\setminus H$ and independent variables $Z_{ij}$ form
\[
 F_g(Y,Z)=\prod_{h\in H}\Bigl(\sum_{i,j}Z_{ij}\bigl((Yh)_{ij}-g_{ij}\bigr)\Bigr).
\]
For $a\in H$ the substitution $Y\mapsto Ya$ permutes the factors, since $h\mapsto ah$ is a bijection of $H$. Thus every coefficient in $Z$ belongs to $\mathcal V$, having degree at most $|H|\le m$ in $Y$. At $Y=I$ the factors are nonzero linear forms in $Z$ since $g\notin H$, so their product is nonzero in $E[Z_{ij}]$. At $Y=g$ the factor indexed by $I\in H$ vanishes. Hence some coefficient $f\in \mathcal V$ satisfies $(R_g f)(I)=f(g)\ne f(I)$. Conversely, every element of $H$ fixes $\mathcal V$ pointwise by definition.

Now take $H=\rho(N)$, of order $|N|\le m$ by faithfulness. Both $\rho(P)$ and $C$ normalize $H$, by normality of $N$ and by $\sigma$-stability with \eqref{eq:linear-conjugacy}. Since $R_A R_B=R_{AB}$, a normalizer element $A$ preserves $\mathcal V$, because $R_h R_A f=R_A R_{A^{-1}hA}f=R_A f$ for $h\in H$ and $f\in \mathcal V$, and likewise for $A^{-1}$. The kernel on $P$ is precisely $N$ by the first assertion and faithfulness. The operator $R_C|_{\mathcal V}$ implements \eqref{eq:linear-conjugacy} for the quotient since substitution is a representation. The dimension bound follows by counting monomials, constants included. The restriction of $\sigma$ to $L^N$ has the required valuation, constant and parameter properties. Total ramification and the quotient group follow from Lemma~\ref{lem:quotients}.
\end{proof}

\begin{proposition}\label{prop:threshold-quotient}
Assume the linear descent hypotheses but no cap. Let $N=P^{r_m+}$. The quotient $P/N$ has linear descent in the dimension range of Lemma~\ref{lem:small-kernel}, last break $r_m$, and normalized different at most $1+r_m$. Thus DCC of capped last breaks in each such dimension would imply DCC of the uncapped $r_m$ for fixed $p,l,j_0,m$.
\end{proposition}

\begin{proof}
The intrinsic minimum formula of Lemma~\ref{lem:coordinates} makes the filtration invariant under $\sigma$, which preserves the valuation and normalizes $P$. Thus $N$ is normal and $\sigma$-stable with $|N|\le m$. Apply Lemma~\ref{lem:small-kernel}. For $v\ge r_m$ the image of $P^{v+}$ is trivial. For $0\le v<r_m$ its order exceeds $m\ge |N|$, so its image is nontrivial. By Lemma~\ref{lem:quotients} these images are the groups $(P/N)^{v+}$. If $r_m=0$ then $N=P^{0+}=P$. In all cases the last break of the quotient is $r_m$, and \eqref{eq:different} gives the bound. For a strictly decreasing sequence of thresholds the quotients have the common cap one plus the first term, and a subsequence has fixed dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dcc}]
Corollary~\ref{cor:capped} at $m=1$ supplies the premise of Proposition~\ref{prop:threshold-quotient} in every dimension, proving the uncapped assertion on thresholds. For last breaks alone \eqref{eq:different} already bounds the original differents in a decreasing sequence by one plus its first term. The assertion on the different is Corollary~\ref{cor:capped}.

Each map $x\mapsto 1-1/h+x/h$ is increasing. A finite union of DCC sets is DCC, since an infinite descent would have an infinite subsequence in one set. Hence the summands \eqref{eq:contribution} form a nonnegative DCC set $\mathcal A$. Every nonempty subset of a DCC subset of $\mathbb R$ has a minimum, by recursive descent otherwise. If $\mathcal A$ has no positive elements the sum assertion is immediate. Otherwise let $\varepsilon$ be its least positive element. In a strictly decreasing sequence of sums beginning with $\Sigma_1$, each sum has at most $\Sigma_1/\varepsilon$ positive terms. Delete zeros, pass to a subsequence with a fixed number of terms, ordered in any way, and in each coordinate in turn select a nondecreasing subsequence by repeatedly choosing the minimum of the remaining tail. The sums are then not strictly decreasing. Translation preserves DCC, so taking the minimum of the positive part gives the last assertion.
\end{proof}

\begin{corollary}\label{cor:tame}
Suppose $K/K_0$ is totally tamely ramified of degree $h$, with $K_0=k((t_0))\subseteq K=k((t))$ over $k$, and $L/K$ is as in the introduction. Then the normalized different of $L/K_0$ is \eqref{eq:contribution}, whether or not $L/K_0$ is Galois.
\end{corollary}

\begin{proof}
Here $t_0=t^h\eta$ for a unit $\eta\in k[[t]]^\times$ and $p\nmid h$. An $h$-th root of the residue of $\eta$ lifts coefficientwise to an $h$-th root of $\eta$, the derivative there being nonzero. Replacing $t$ by $t\eta^{1/h}$ exhibits its minimal polynomial $X^h-t_0$ by degree and valuations. It splits in $K$ since $k$ contains all $h$-th roots of unity. The proof of Lemma~\ref{lem:different} uses no $p$-group assumption, so the different exponent of $K/K_0$ is $h-1$.

Let $\varpi$ generate $\Diff_{K/K_0}$. The trace in a tower is the composite of the traces, by block traces in a product basis. Thus $x$ is trace-dual to $\cO_L$ over $\cO_{K_0}$ if and only if $\Tr_{L/K}(x\cO_L)\subseteq \varpi^{-1}\cO_K$, testing also multiples by $\cO_K$ in one direction and using the definition of the dual in the other. Equivalently $\varpi x\in\Diff_{L/K}^{-1}$. Inverting ideals and taking integral valuations gives $v_L(\Diff_{L/K_0})=e(h-1)+eD_P$. Divide by $eh$.
\end{proof}

\section{Examples and limits}\label{sec:examples}

We illustrate the roles of the descent condition and of the normalization of the different.

\begin{example}\label{ex:additive}
Let $\Gamma\subset k$ be a finite additive subgroup of order $q_0=p^n$, $n\ge1$, and let $\lambda\in k^\times$. Take $L=k((\pi))$, $y=\pi^{-1}$ and
\[
 t=\frac{\lambda}{\prod_{\beta\in \Gamma}(y-\beta)}.
\]
The $\pi$-order of $t$ is $q_0$. The powers $1,\ldots,\pi^{q_0-1}$ are independent over $k((t))$ by valuations, and they span. To see this, successively cancel a leading term of order $iq_0+i'$, $0\le i'<q_0$, by a scalar multiple of $t^{i}\pi^{i'}$. The orders strictly increase, and grouping by $i'$ gives Laurent series in $t$. The translations $g_\beta(y)=y+\beta$ act by the invertible substitutions $\pi\mapsto\pi/(1+\beta\pi)$ and fix $t$ by permuting the factors, so they account for the full Galois group. Every nonidentity displacement $g_\beta\pi-\pi$ has order two. Thus $b=1$ and
\[
 D_P=2(1-p^{-n}).
\]

For fixed $p,j_0$, let $k$ be an algebraic closure of $\overline{\mathbb F}_p(x)$ for a transcendental $x$. The automorphism fixing $x$ and acting by the $p^{j_0}$-power on algebraic constants extends to $k$. To see this, enumerate this countable algebraic closure and extend the embedding successively by roots of transported minimal polynomials. Its image is algebraically closed and contains the base, so it equals $k$. Take $\lambda=1$ and $\Gamma$ the prime-field span of $1,x,\ldots,x^{n-1}$. Extend the automorphism coefficientwise, fixing $\pi$. It fixes $t$ and commutes with all translations. Write $\mathbf e_{ij}$ for the matrix units. Any additive isomorphism $\chi:\Gamma\to E=\mathbb F_{p^n}$ gives $\rho(g_\beta)=I+\chi(\beta)\mathbf e_{12}$ with $C=I$. Hence $l=2$ and $D=2$ suffice for infinitely many distinct differents, with unbounded group orders and degrees of coefficient fields.

Fix one such example with $p^n>2$, so that $D_P>1$. Then $1+(D_P-1)/h$ decreases strictly as $h$ increases through integers prime to $p$, even for the towers obtained by taking $t_0=t^h$. Thus the bound on $h$ in Theorem~\ref{thm:dcc} is necessary. For the purely numerical assertion on sums no coprimality is required.
\end{example}

\begin{example}\label{ex:conjugation}
In Example~\ref{ex:additive} take $p=5$, $k=\overline{\mathbb F}_5$, $\Gamma=E=\mathbb F_5$, $\gamma_0=2$ and $\lambda^4=\gamma_0^{-1}$. Then $y^5-y=\lambda/t$. Let $\sigma$ act on $k$ by the fifth power and send $\pi$ to $\gamma_0\pi$. This preserves the valuation, and it fixes $t$ since $\lambda^5=\gamma_0^{-1}\lambda$. We have $\sigma g_\beta\sigma^{-1}=g_{\gamma_0\beta}$, so $\rho(g_\beta)=I+\beta\mathbf e_{12}$ and $C=\operatorname{diag}(\gamma_0,1)$ satisfy \eqref{eq:linear-conjugacy}. The solution $X=I+y\mathbf e_{12}$ gives $U=I+(\lambda/t)\mathbf e_{12}$. But $C^{-1}\sigma(X)C=I+\gamma_0^{-2}y\mathbf e_{12}$ has right multiplier $I+4\beta\mathbf e_{12}$, not the required one. This is why Lemma~\ref{lem:tuple} uses $C\sigma(X)C^{-1}$.

Independently, for the formal input $p=2$, $U=I+t^{-1}\mathbf e_{12}+t^{-3}\mathbf e_{23}$, the $(1,3)$ entry of \eqref{eq:product} has coefficient one at the exponent $-5/4$, whereas in the reversed product this coefficient is zero. Indeed $2^{-i}+3\cdot2^{-j}=5/4$ with distinct positive indices has only the solution $(i,j)=(1,2)$, since $j=1$ is too large and $j\ge3$ gives a sum at most $1/2+3/8$. Only $\mathbf e_{12}\mathbf e_{23}$ contributes.
\end{example}

\begin{example}\label{ex:parameter}
Let $k$ be an algebraic closure of $\Fp(\theta)$ for a transcendental $\theta$, and choose an automorphism of $k$ fixing $\theta$ and inducing the $p$-power map on the algebraic constants, by extending the corresponding automorphism of $\overline{\mathbb F}_p(\theta)$. Let $\sigma$ be the automorphism of $k((x))$ acting by this automorphism on coefficients and by $x\mapsto\theta x$. This is invertible and valuation preserving. Every coefficient has a finite orbit, since it is algebraic over the fixed field $\Fp(\theta)$. A fixed parameter with initial term $\alpha x$ would give $\alpha=\theta\sigma(\alpha)$, and iterating through the period of $\alpha\ne0$ would give $\theta^{n}=1$ for some $n>0$. Thus a fixed parameter cannot be inferred from these data.
\end{example}

\end{document}